\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=27mm,top=24mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,enumitem,xcolor}
\definecolor{accent}{HTML}{14625D}
\usepackage[unicode,colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,bookmarksnumbered]{hyperref}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{accent}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{accent}}{\thesubsection}{.6em}{}
\setlist{topsep=.25em,itemsep=.25em}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\DeclareMathOperator{\Cov}{Cov}

\newcommand{\E}{\mathbb E}

\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\Abs}[1]{\left|#1\right|}

\newcommand{\eps}{\varepsilon}
\newcommand{\msc}[1]{\noindent{\small\textbf{Mathematics Subject Classification (2020).} #1.}\par\medskip}
\newcommand{\axiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\head}[2]{
\noindent{\small\color{accent}\textbf{PREPRINT}\hfill 15 December 2026}\par
\noindent\textcolor{accent}{\rule{\linewidth}{.7pt}}\par\medskip
{\noindent\LARGE\bfseries #1\par}\smallskip
{\noindent\textbf{Wentao Meng}, contributor\quad
\href{https://orcid.org/0009-0009-7776-1266}{\small ORCID 0009-0009-7776-1266}\par}
\medskip\noindent\textbf{Abstract.} #2\par\medskip}
\newcommand{\disclosure}{\section*{Disclosure}
OpenAI Codex was the principal tool for mathematical exploration and manuscript preparation. This text is primarily AI-generated. The contributor has checked and understood parts of the work. No independent peer review is claimed.}
\hypersetup{pdftitle={Peak detection for functional white noise from noisy random evaluations},pdfauthor={Wentao Meng (contributor)}}
\begin{document}
\head{Peak detection for functional white noise from noisy random evaluations}{We test serial uncorrelatedness of a stationary multivariate functional process observed at independently scattered random locations with additive noise. We obtain the minimax order of separation in the supremum norm of lagged covariance functions under exponential strong mixing and sub-Gaussian increments. Three terms reflect complete-curve fluctuations, localization on a single spatial axis, and simultaneous contributions of multiple aspect ratios on two axes. The test adapts to both the lag window and the increment exponent. It uses pooled lagged pairs without reconstructing individual curves. Only a variance bound is required for the measurement noise.}
\msc{62M10, 62G10, 62R10}

\section{Experiment and separation rate}
Chang, Jiang, Qiao and Yang \cite{chang} develop a white-noise test for high-dimensional functional time series. Their Section~3.1 and Remark~4 give sufficient sampling conditions for a route through individual curve smoothing. We investigate the sampling requirements of the testing problem itself under an explicit independent design. Our target is the largest absolute lagged covariance, with both spatial points, the component pair and the lag unknown.

Related problems include tensor-structured covariance estimation with independent designs \cite{cai}, covariance inference under varying sampling frequencies \cite{hu}, covariance testing from discrete observations \cite{zhou} and estimation of high-dimensional functional covariance and spectral density \cite{li}. Our separation rate is for peak detection over positive lags. It does not concern simultaneous confidence bands or an integrated covariance error.

Let $X_t=(X_{t,i})_{i=1}^p$ be stationary with real continuous paths on $[0,1]$. Observe locations $U_{t,i,a}$ and responses
\[
 W_{t,i,a}=X_{t,i}(U_{t,i,a})+\xi_{t,i,a},\qquad
 1\le t\le n,\quad 1\le i\le p,\quad 1\le a\le N .
\]
Locations are iid with a common unknown density between fixed positive bounds. The errors are iid with mean zero and variance bounded by a fixed positive constant. The entire design array, the error array and the process are mutually independent. In particular the locations are not a shared grid. This assumption is stronger than independence imposed separately within each observation row. Allow any positive integer $N$.

Suppose $p\ge2$, $\log p\le C_0n^{1/5}$ and
\begin{equation}\label{hyp}
 \alpha_{\rm mix}(h)\le A e^{-bh},\qquad
 \|X_{t,i}(0)\|_{\psi_2}\le K,\quad
 \|X_{t,i}(u)-X_{t,i}(v)\|_{\psi_2}\le K|u-v|^\kappa,
 \quad 0<\kappa_0\le\kappa\le1 .
\end{equation}
Here $\alpha_{\rm mix}$ is the maximum absolute discrepancy between joint and product event probabilities for past and future separated by at least $h$ time steps, taking suprema. The norm $\|\cdot\|_{\psi_2}$ uses the Young function $e^{x^2}-1$. Means can be unknown. Set
\[
 \Gamma_{h,ii'}(x,y)=\Cov(X_{t+h,i}(x),X_{t,i'}(y)),\qquad
 M(L)=\sup_{1\le h\le L,\,i,i',\,x,y}|\Gamma_{h,ii'}(x,y)|.
\]
The null is $M(\infty)=0$. It allows higher-order temporal dependence. For $L\ge1$, possibly infinite, put
\[
 \lambda=1+\log n,\quad Q=\log(enp),\quad H=L\wedge\lceil\log n\rceil,\quad
 \gamma=\frac{\kappa}{2\kappa+1},
\]
\begin{equation}\label{rates}
 r_0=\sqrt{\frac{\log(2pH)}n},\qquad
 r_1=\left(\frac Q{nN}\right)^\gamma,\qquad
 r_2=\lambda^{1-\gamma}\left(\frac Q{nN^2}\right)^\gamma,\qquad
 R=\max(r_0,r_1,r_2).
\end{equation}
\begin{theorem}\label{result}
Fix $\alpha,\beta>0$ with $\alpha+\beta<1$. For all sufficiently large $n$ there is a level-$\alpha$ test using the class bounds and $\kappa_0$, independent of $\kappa,L$, with type II error at most $\beta$ whenever $M(L)\ge C R$, simultaneously for every admissible $\kappa,L$. Conversely, for each given $\kappa,L$, any level-$\alpha$ test has type II error greater than $\beta$ at some alternative with $M(L)\ge c R$. Uniform design, Gaussian process and Gaussian measurement errors suffice for the lower bound. The constants depend only on the fixed class and error bounds.
\end{theorem}
The same rate holds for testing $M(L)=0$ with a specified window by restricting the scan. The rate concerns absolute peaks. The crossover $r_1=r_2$ occurs at $N=\lambda^{1+1/\kappa}$. Attaining complete-curve order requires and suffices, up to constants, that
\[
 N\gtrsim (Q/n)\left[n/\log(2pH)\right]^{1/(2\gamma)} .
\]
Indeed this condition controls $r_1$ and implies $N$ exceeds the crossover for large $n$ uniformly in $\kappa$. If $p\ge n^\upsilon$ for fixed $\upsilon>0$, this simplifies to $N\gtrsim(n/\log p)^{1/(2\kappa)}$. The stronger sample size in \cite[Remark~4]{chang} is sufficient for their particular smoothing argument.

\section{Temporal moment bounds}
We give the scalar estimates needed to separate the time series from the additional randomness in the measurements. Constants below may change between uses. Set $m=\lfloor n/4\rfloor$ and $H_0=\lceil C_b\log n\rceil$ with $C_b$ sufficiently large. For two sigma fields with mixing coefficient $\delta$,
\begin{equation}\label{cov}
 |\Cov(U,V)|\le C\sqrt{\delta}\,\|U\|_4\|V\|_4
\end{equation}
for scalar variables measurable on opposite sides. Normalize fourth moments, truncate at $\pm\delta^{-1/4}$, and use layer integration for the truncated covariance. Each discarded tail has $L^{4/3}$ norm at most $\sqrt\delta$. For $\delta=0$ use independence. In particular lags beyond $H_0$ contribute $o(n^{-1/2})$ to the peak.

\begin{lemma}\label{moment}
Suppose $Y_t,Y'_t$ are two centered sub-Gaussian scalar functions of the time-$t$ observation of an exponentially mixing stationary process, with common bounds. Let $U_t=Y_{t+h}Y'_t-\E(Y_{t+h}Y'_t)$, $1\le h\le H_0$. Then for integers $1\le q\le q_n=\lceil n^{1/5}\log n\rceil$ and an interval $I$ of at most $n$ consecutive times,
\[
 \Big\|\sum_{t\in I} U_t\Big\|_{2q}\le C\sqrt{nq}.
\]
\end{lemma}
\begin{proof}
Apply \eqref{cov} at the largest gap among $0,h,k,k+h$. The fourth moment minus its three pairings is $O(e^{-c\max(h,|k|)})$. A singleton on one side has zero mean, while a two-two split cancels one pairing and each remaining pairing crosses the gap. Thus
\[
 |\Cov(U_0,U_k)|\lesssim e^{-c\max(h,|k|)}+e^{-2c|k|}
                  +e^{-c(|k-h|+|k+h|)} .
\]
These terms sum uniformly in $h$, giving a variance bound $C|I|$. Also $\|U_t\|_j\le Cj$ for $j\ge2$ by the marginal bounds.

Use blocks of length $B=\lceil C_1(q+1)\log n\rceil$, separating odd and even blocks. Write $D_a$ for a block sum of one parity, allowing a last partial block. In the expansion of the $2q$-th moment, factor the products across distinct blocks in time order using \eqref{cov}. There are at most $2q-1$ cuts in a product. By H\"older and $\|D_a\|_j\le CBj$, the total error over at most $n^{2q}$ terms is bounded by
$Cqn^{2q}e^{-c(B-H_0)}(CBq)^{2q}=o(1)$
for large enough $C_1$. Hence it suffices to bound the moment of independent blocks with matching marginal laws.
For $j\ge2$,
\[
 \E|D_a|^j\le j! C^j B^{3j/2-2}.
\]
Use the variance bound at two, the crude moment estimate and $j^j\le e^j j!$ for $j\ge4$, and Cauchy--Schwarz for $j=3$. No singleton contributes. For $k$ distinct blocks there are at most $2^{2q}$ multiplicity patterns. Summing the multinomial expansion gives
\begin{align*}
 \E_\otimes\Big|\sum_a D_a\Big|^{2q}
 &\le C^{2q}\sum_{k=1}^q\frac{(2q)!}{k!}(n/B)^k B^{3q-2k}\\
 &\le(Cnq)^q\sum_{j=0}^{q-1}(Cq B^3/n)^j .
\end{align*}
Here $j=q-k$, we used $(2q)!/k!\le(2q)^{2q-k}$, and $q B^3/n=O(n^{-1/5}(\log n)^7)=o(1)$ uniformly. The term at $k=q$ is of variance order, and the displayed geometric sum controls all products containing multiplicities above two. Combine both parities by Minkowski.
\end{proof}

Two independent copies of the process together have mixing coefficient bounded by the sum of the two coefficients. Indeed, first fix one copy and apply the event bound to the other, then use layer integration for the resulting conditional probabilities. Lemma~\ref{moment} therefore applies to the centered difference of two copies divided by $\sqrt2$. It applies also with independent copies replaced by the two segments $m+t,3m+t$, $1\le t\le m$, keeping the independent-copy centering in the lag products. To see this expand the even moment, separate the two segments using \eqref{cov}, and use H\"older on the scalar products. For each of at most $(Cn)^{2q}$ monomials, split it into a product on each of the two segments, each involving at most $4q$ scalar factors or constants. Its error is bounded by $C e^{-cm}(Cq)^{2q}$ using fourth norms of the products and marginal bounds at order at most $16q$. The aggregate error is at most $(Cnq)^{Cq}e^{-cn}$ due to the gap of at least $m$, negligible uniformly over the claimed moments. This argument needs only moment comparison.

\paragraph{A path event.}
Let $R_{t,i}=1+\|X_{t,i}\|_{C^{\kappa_0/2}}$, using the supremum and H\"older seminorm. These have uniformly bounded sub-Gaussian norms. Indeed at dyadic level $j$, the maximum neighboring increment has sub-Gaussian norm bounded by $C\sqrt{j+1}\,2^{-\kappa_0j}$. Approximate each endpoint at successive dyadic levels, starting at the scale of the distance of two points, and sum the bounds weighted by $2^{j\kappa_0/2}$. We need the event
\begin{equation}\label{path}
 \max_i n^{-1}\sum_t R_{t,i}^4\le C
\end{equation}
with arbitrarily high fixed probability. Take $q=\lceil C_2Q\rceil$, blocks of length $B=\lceil C_3(q+1)\log n\rceil$, and each parity separately, with $D\asymp n/B$ blocks and zero padding. Each block average $T$ of fourth powers satisfies $\E T^j\le C^j(j!)^2$. In the $q$-th moment of their average, each mixed product separates with error at most $Cqe^{-cB}(Cq)^{2q}$ by \eqref{cov}. For independent blocks group by the number $k$ of distinct blocks. Since $\prod j_i!\le q^{q-k}$ for positive multiplicities summing to $q$,
\[
 D^{-q}\sum_{k=1}^q\frac{D^k q!}{k!}C^q
 \sum_{\substack{\sum j_i=q\\ j_i\ge1}}\prod_i j_i!
 \le (2C)^q\sum_{k=1}^q(q^2/D)^{q-k}\le(C')^q.
\]
Indeed $q^2/D=o(1)$. Markov and a union bound over $p$ prove \eqref{path}.

\section{A multiscale estimator of lagged products}
For the dyadic cell $I_j(x)$ of length $2^{-j}$ containing $x$ use a consistent half-open convention, including 1 in the final cell. Write $\pi_{j,x}=\PP(U\in I_j(x))$, $P_j f(x)=\E[f(U)\mid U\in I_j(x)]$ and $\Delta_j=P_j-P_{j-1}$ with $P_{-1}=0$. Minkowski gives $\|\Delta_j X(x)\|_{\psi_2}\le C2^{-\kappa j}$. Expanding both axes and summing geometric series gives, suppressing lag and component indices,
\begin{equation}\label{bias}
 \Big\|\Gamma-\sum_{\substack{j,k\le u\\j+k\le v}}
       (\Delta_j\otimes\Delta_k)\Gamma\Big\|_\infty
 \le C[2^{-\kappa u}+(v+1)2^{-\kappa v}],\qquad u\le v\le 2u.
\end{equation}

Use positions only from the first component at times $1,\ldots,m$ to estimate cell masses. Clip proportions to the known density bounds multiplied by cell length, and set $\widehat\pi_{0,x}=1$. Let
\[
 J_*=\lceil (4/\kappa_0)\log_2 n\rceil,\quad
 u_*=\min\left(J_*,\left\lfloor\frac{\log_2(nN/Q)}{2\kappa_0+1}\right\rfloor\right).
\]
With arbitrarily high fixed probability, simultaneously up to $u_*$,
\begin{equation}\label{pilot}
 |\pi_{j,x}/\widehat\pi_{j,x}-1|\le C\eps_j,\qquad
 \eps_j=\sqrt{Q\,2^j/(nN)}\le 2^{-\kappa_0j}.
\end{equation}
This follows by the binomial Bernstein bound and a union bound over polynomially many cells. Condition on any such pilot, which is independent of the latent curves and remaining measurements. Define
\[
 \phi_{j,x}(z)=\frac{\ind_{I_j(x)}(z)}{\widehat\pi_{j,x}}
       -\frac{\ind_{I_{j-1}(x)}(z)}{\widehat\pi_{j-1,x}},\qquad
 \widehat\Delta_j f(x)=\E_U[\phi_{j,x}(U)f(U)],
\]
omitting the second term at zero. Then $\|(\widehat\Delta_j-\Delta_j)X(x)\|_{\psi_2}\le C\eps_j$. The total change in the sum in \eqref{bias} is at most $C(\eps_u+\eps_u^2)$ since the genuine increments are summable and $\sum_{j\le u}\eps_j\lesssim\eps_u$. A zero kernel stays zero under either operator.

Write $\widetilde X_{t,i}=(X_{m+t,i}-X_{3m+t,i})/\sqrt2$ and $\widetilde R_{t,i}=R_{m+t,i}+R_{3m+t,i}$. Applying Lemma~\ref{moment} and the two-segment comparison to the standardized transforms $2^{\kappa_0j}\widehat\Delta_j X$ gives, for $q\le q_n$, $j,k\le u_*$ and $h\le H_0$,
\begin{equation}\label{latent}
 \begin{aligned}
 &\Big\|\frac1{m-h}\sum_{t=1}^{m-h}
 \widehat\Delta_j\widetilde X_{t+h,i}(x)\widehat\Delta_k\widetilde X_{t,i'}(y)
 -(\widehat\Delta_j\otimes\widehat\Delta_k)\Gamma_{h,ii'}(x,y)\Big\|_{2q}\\
 &\hspace{32mm}\le C2^{-\kappa_0(j+k)}\sqrt{q/n}.
 \end{aligned}
\end{equation}
The independent-copy difference removes the mean and preserves the lag covariance.

\subsection{Pooling aspect ratios before truncation}
Put $M_{t,i}=N^{-1}\sum_aW_{t,i,a}\delta_{U_{t,i,a}}$ and $D_{t,i}=(M_{m+t,i}-M_{3m+t,i})/\sqrt2$. For $0\le l\le2u_*$ and $\lceil l/2\rceil\le r\le\min(l,u_*)$, set
\[
 K_{lr}(z,z')=\sum_{j=l-r}^r\phi_{j,x}(z)\phi_{l-j,y}(z'),\qquad
 S_t=\iint K_{lr}\,\dd D_{t+h,i}\,\dd D_{t,i'}.
\]
Condition on the pilot and all latent curves, denoting this information by $\mathcal X$. Since $h>0$, the measurement rows are conditionally independent, so $\bar S_t=\E(S_t\mid\mathcal X)$ is the corresponding sum of products in \eqref{latent}. We have
\begin{align}
 \E(S_t^2\mid\mathcal X)&\le C\widetilde R_{t+h,i}^2\widetilde R_{t,i'}^2 B_{lr},\label{secmo}\\
 B_{lr}&=(l+1)^2 2^{-\kappa_0 l}+N^{-1}2^r 2^{-\kappa_0(l-r)}
                  +N^{-2}(l+1)2^l.\notag
\end{align}
Indeed $\Abs{\widehat\Delta_j X}\le CR_{t,i}2^{-\kappa_0j/2}$ by the path modulus and \eqref{pilot}, giving the first term. The centered error of $D_{t,i}$ integrated against $g$ has conditional variance at most $C\widetilde R_{t,i}^2\|g\|_{L^2(P_U)}^2/N$. With one centered factor use $\|\phi_{j,x}\|_2\lesssim2^{j/2}$ and sum $2^{j/2-\kappa_0(l-j)/2}$ geometrically up to $r$, yielding the second term. With two centered factors use successive conditioning to get the factor $\|K_{lr}\|_2^2/N^2$. Since $\|\phi_j\|_1\le C$ and $\|\phi_j\|_\infty\le C2^j$, the inner product at levels $j,k$ has magnitude at most $C2^{\min(j,k)}$. Multiplying the two axes gives $C2^{l-|j-k|}$, hence $\|K_{lr}\|_2^2\le C(l+1)2^l$. This last bound accounts for the gain from pooling across shapes.

Let $q_{hl}=\lceil C_4[\log(2ph)+l]\rceil$, $a_{hlr}=\sqrt{q_{hl}/(nB_{lr})}$ and $\psi(z)=\operatorname{sgn}(z)\log(1+|z|+z^2/2)$. Use
\[
 \widehat G_{hlr}=(m-h)^{-1}\sum_{t=1}^{m-h}\psi(a_{hlr}S_t)/a_{hlr}.
\]
The bound $e^{\pm\psi(z)}\le1\pm z+z^2/2$ controls the conditional exponential moment after subtracting the signed mean and half the second moment of the scaled argument. Color consecutive edges $(t,t+h)$ alternately on each chain modulo $h$. Edges of each color use disjoint rows. On \eqref{path}, \eqref{secmo} gives total conditional second moment at most $CnB_{lr}$ by Cauchy--Schwarz. For each color class $\mathcal C$, conditional independence bounds
\[
 \E\left[\exp\left\{\sum_{t\in\mathcal C}
  \left(\pm\psi(a_{hlr}S_t)\mp a_{hlr}\bar S_t
        -a_{hlr}^2\E[S_t^2\mid\mathcal X]/2\right)\right\}
        \,\middle|\,\mathcal X\right]\le1 .
\]
Applying exponential Markov to both signs within each color yields
\[
 \Abs{\widehat G_{hlr}-(m-h)^{-1}\sum_t\bar S_t}
 \le C\sqrt{B_{lr}q_{hl}/n}
\]
except on a conditional event of probability at most $4e^{-q_{hl}}$.

\subsection{Simultaneous calibration and power}
For fixed $h,l$ there are at most $p^2(l+1)2^{2l}$ component, resolution and position combinations, since the values are cellwise constant. Apply Markov at order $2q_{hl}$ in \eqref{latent}, also allowing the $l+1$ terms in each sum. Together with the conditional bound, the failure probabilities are summable over all $h,l$ at arbitrarily small total cost for large $C_4$. Here $q_{hl}=O(Q)\le q_n$ for large $n$. Include the pilot and path events and choose the total failure probability at most $\min(\alpha,\beta)$.

For $0\le u\le u_*$, $u\le v\le\min(J_*,2u)$ set $\widehat\Gamma_h^{uv}=\sum_{l=0}^v\widehat G_{hl,\min(l,u)}$. Uniformly on the preceding event the maximum over component pairs and locations of the difference from the sum in \eqref{bias} is at most $C D_{huv}$, where
\[
 D_{huv}=\sqrt{\frac{\log(2ph)}n}
    +\sqrt{\frac{Q\,2^u}{nN}}+\sqrt{\frac{Q(v+1)2^v}{nN^2}} .
\]
For the first term, sum $(l+1)2^{-\kappa_0l/2}\sqrt{\log(2ph)+l}$ over $l$. The second summand from \eqref{secmo} grows geometrically until $l=u$ and then decays geometrically. The third grows geometrically. The pilot error is absorbed by the second term.

Reject if any estimated peak for $h\le H_0$ exceeds $CD_{huv}$. Under the null the truncated targets vanish. For power use the candidates
\begin{align*}
 u&=\min\left(J_*,\left\lfloor\frac{\log_2(nN/Q)}{2\kappa+1}\right\rfloor\right),\\
 v&=\min\left(J_*,2u,\left\lfloor\frac{\log_2(nN^2\lambda/Q)}{2\kappa+1}\right\rfloor\right).
\end{align*}
Since $n/(Q\lambda)\to\infty$, without the cap the second chosen resolution lies between $u$ and $2u$ for large $n$. To see the rounding, the logarithms before flooring satisfy
\[
 2\log_2(nN/Q)-\log_2(nN^2\lambda/Q)=\log_2(n/(Q\lambda))\longrightarrow\infty ,
\]
so the upper constraint $2u$ causes no additional loss. At the cap the associated bias is $O(n^{-4}\log n)$. Otherwise $2^{-\kappa u}\asymp r_1$ and $(v+1)2^{-\kappa v}\lesssim r_2$ since $v\le J_*$. Also $D_{huv}\lesssim R$ for $h\le L\wedge H_0$. Equations \eqref{bias} and \eqref{cov} now give the claimed power.

\section{Three families of lower bounds}
Use uniform locations and independent standard normal errors, rescaling the entire observation by a small constant if necessary. Split components into $P=\lfloor p/2\rfloor$ pairs $(A,B)$. Start with independent standard Gaussian coefficients across components and times. Each alternative changes one pair by matching certain coefficients of $A_{t+h}$ with distinct coefficients of $B_t$ at correlation $\theta$, on the entire bilateral time axis. For gaps up to $h$ the maximal past-future correlation is at most $|\theta|$ by expansion in orthonormal Hermite products for the independent Gaussian pairs, first on finite blocks and then by approximation. Thus the mixing coefficient is at most $|\theta|/4$ there and zero thereafter.

Given positions, let $V_A,V_B$ be the marginal covariance matrices, unchanged across alternatives, and $F$ a cross-covariance. The whitened matrix $D=V_A^{-1/2}F V_B^{-1/2}$ has norm at most $|\theta|$ because a one-side loading matrix $G$ obeys $V\ge GG^\top$. Denote conditional likelihood ratios by $L_D$. For $\|D\|,\|D'\|\le1/2$ Gaussian integration gives
\[
 \E_0 L_D L_{D'}=\det(I-DD'^\top)^{-1},\qquad
 \E_0 L_D^2\le\exp(C\|D\|_{\rm HS}^2).
\]
Indeed for the symmetric off-diagonal block matrix $K_D$ with upper right block $D$, the combined precision is $(I+K_D)^{-1}+(I+K_{D'})^{-1}-I\succ0$. Multiplying on the left and right by the two corresponding covariances gives $I-K_DK_{D'}$, whose determinant is the square of $\det(I-DD'^\top)$. Distinct component pairs have cross moment one.

\subsection{Complete curves}
Take one standard normal coefficient times the constant function per component. Mix over $P$ pairs and $h\le H'=\min(L,\lfloor c_b\log n\rfloor)$ with $0<c_b<\min(1,1/(4b))$. Let $\theta=c\sqrt{\log(2pH)/n}$, so $\theta e^{bH'}=o(1)$. In the experiment revealing complete coefficients, $D$ is a time shift multiplied by $\theta$. Different lags give strictly triangular $DD'^\top$ and cross moment one. The variance of the mixture likelihood ratio is at most $(\exp(Cn\theta^2)-1)/(PH')$. Choosing $c$ small makes total variation less than $1-\alpha-\beta$ uniformly, including bounded $pH$. Independent randomization gives the discrete observations, proving the $r_0$ bound.

\subsection{One localized axis}
Now take $h=1$ and fixed $\theta>0$ small enough for the mixing constraint. Set $J=\lceil\log_2(nN/Q)/(2\kappa+1)\rceil$, $f(u)=(2-2|u|)_+\wedge1$. Place $M\asymp2^J$ interior centers $z_d$ at spacing at least $3\cdot2^{-J}$. Use
\[
 A_t(x)=\sum_d2^{-\kappa J} f(2^J(x-z_d))Z_{t,d}
\]
and a constant standard normal curve $B_t$. Couple one center with $B$ per alternative. Disjoint supports give increment standard deviation at most $C\min(2^{-\kappa J},2^{(1-\kappa)J}|x-y|)$, so \eqref{hyp} holds up to rescaling. The peak is $\theta2^{-\kappa J}\asymp\theta r_1$.
For a single time pair $D$ has rank one and
\[
 \|D\|_{\rm HS}^2\le\theta^2\min(1,2^{-2\kappa J}\#\{a:|U_{t+1,A,a}-z_d|\le2^{-J}\}).
\]
Use the bounded exponent in the likelihood estimate and average over locations. The second moment for one time pair is at most $1+C\theta^2 N2^{-(2\kappa+1)J}$. Distinct time pairs use disjoint rows, giving the bound $\exp(C\theta^2 Q)$ overall. Different centers have cross moment one since conditional on positions and all $B$ measurements the corresponding $A$ subrows are independent under the null and each conditional ratio integrates to one. The null already contains all centers. In particular, for $L_{j,d}$ the likelihood ratio for component pair $j$ and location $d$,
\[
 \E_0\left(\frac1{PM}\sum_{j,d}L_{j,d}-1\right)^2
 \le\frac{\exp(C\theta^2Q)-1}{PM}.
\]
Here $J\gtrsim\log n$ by the allowed range of $p$, while $\log P\ge\log p-O(1)$. Since $\log(PM)\gtrsim Q$, uniform mixing over pairs and centers makes the variance tend to zero for small fixed $\theta$.

\subsection{Many matching aspect ratios}
Only $N\le\lambda^{1+1/\kappa}$ needs treatment. Take
\[
 J=\left\lceil\frac{\log_2(nN^2\lambda/Q)}{2\kappa+1}\right\rceil\asymp\log n,\qquad
 \mathcal J=\{\lceil J/4\rceil,\ldots,\lfloor3J/4\rfloor\}.
\]
Place $M\asymp2^{J/4}$ centers separated by $3\cdot2^{-J/4}$. On each side use independent coefficients in
\[
 \sum_{d=1}^M\sum_{j\in\mathcal J}2^{-\kappa j}f(2^j(x-z_d))Z_{t,d,j}.
\]
At the selected center couple level $j$ of $A$ to level $J-j$ of $B$ at lag one. The increment bound holds uniformly even at $\kappa=1$. For distance $a=|x-y|$, sum the finer scales $2^{-j}<a$ geometrically. At coarser scales the nonzero slope regions are disjoint almost everywhere, both between centers and across scales of a single center. Hence the derivative of the coefficient vector has norm at most $Ca^{\kappa-1}$ there. Integration proves the bound. Point variances are bounded by a geometric sum.

The selected kernel equals
\[
 \Gamma(x,y)=\theta 2^{-\kappa J}\sum_{j\in\mathcal J}f(2^j(x-z_d))f(2^{J-j}(y-z_d)).
\]
Its peak is of order $\theta J2^{-\kappa J}\asymp\theta r_2$, while the overlap of rectangles at $j,k$ is at most $C2^{-J-|j-k|}$. Thus $\iint|\Gamma|^2\le C\theta^2J2^{-(2\kappa+1)J}$. Since both marginal measurement covariances dominate the identity, the squared Hilbert--Schmidt norm of $D$ is at most the sum of squared kernel values over the $N^2$ pairs. It is uniformly $O(\theta^2N^2J^2 2^{-2\kappa J})=o(1)$ by the polylogarithmic bound on $N$ and $\kappa\ge\kappa_0$. Averaging as above gives second moment at most $1+C\theta^2N^2J2^{-(2\kappa+1)J}$ per time pair and at most $\exp(C\theta^2 Q)$ overall. Distinct centers use disjoint subrows and again have cross moment one. Since $\log(PM)\gtrsim Q$, the mixture has vanishing likelihood variance. Taking the largest of the three bounds proves Theorem~\ref{result}.

\disclosure

\end{document}